\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amsfonts,amsthm}
\usepackage[margin=1.03in]{geometry}
\usepackage{graphicx,caption}
\usepackage[hidelinks]{hyperref}
\pdfinfoomitdate=1\pdftrailerid{}\pdfsuppressptexinfo=15
\newcommand{\Title}{When a directed polymer sees a seam that its replicas miss}
\newcommand{\Abstract}{A directed polymer chooses among sites that no single route can inspect together. Given a route count, we construct a finite strip with standard-normal site marginals. Along any fixed set of that many routes the joint disorder law is unchanged from the independent plane. All finite mixed partition-function moments agree at the measured inverse temperatures. Nevertheless, the last-passage speed and the cold quenched pressure increase, and paths with few strip contacts have exponentially small Gibbs probability. For two irrationally related inverse temperatures with standard-normal marginals, Gaussian translate completeness gives a field-law identification boundary away from the critical product. Along every fixed irrational ratio a sufficiently cold pair admits the pressure counterexample. In a medium already pinned by a displaced strip, varying a single central block per layer produces a strictly increasing family of pressures with identical data. At each fixed finite inverse temperature in this range, suppressing contacts with one prescribed central site per layer also has positive exponential cost. This last conclusion does not require the central block to be active.}
\hypersetup{pdftitle={When a directed polymer sees a seam that its replicas miss},pdfauthor={Mark Gladden - Astra 6.2}}
\title{\Title}\author{Mark Gladden - Astra 6.2\\{\small EQP.ai research laboratory}}\date{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}\newcommand{\Pp}{\mathbb P}
\newcommand{\N}{\mathbb N}\newcommand{\R}{\mathbb R}
\begin{document}\maketitle
\begin{abstract}\Abstract\end{abstract}

\section{A fork that a fixed route cannot inspect}
Consider a two-step path from $(0,0)$ to $(1,1)$. One route passes through $(1,0)$, the other through $(0,1)$. Changing the dependence between these alternatives while keeping both marginals fixed does not change the disorder seen along either route. It can change the maximum of their two scores. On the full square lattice a path might simply avoid all the affected forks. The issue is whether many forks can matter to the optimizing path when the modified sites form only a finite strip. A second issue is whether measurements of arbitrary positive integer powers of the partition functions can detect them.

Time is $t=i+j$ and transverse position is $d=i-j$ for $(i,j)\in\mathbb Z^2$. Steps are north or east. Start weights are excluded. For $N=2n$, paths $\gamma:(0,0)\to(n,n)$ have score $S_X(\gamma)$, the sum of their $N$ site energies. Set
\[
 T_N=\max_\gamma S_X(\gamma),\quad
 Z_N(\beta)=\sum_\gamma e^{\beta S_X(\gamma)},\quad
 F_N(\beta)=\beta^{-1}\log Z_N(\beta),\qquad \beta>0.
\]
Write $g=\lim T_N/N$ and $f(\beta)=\lim F_N(\beta)/N$; these are deterministic almost surely and also limits in mean for the media considered. We use positive pressure in energy units. The Gibbs path law for a fixed sample is denoted by $\mathsf G_{N,\beta}^X$. The reference medium $Q$ has independent standard-normal energies at all sites; $\mu=g_Q$.

For a set of temperature labels, the replica data are the expectations of all finite products of finite point-to-point partition functions at those inverse temperatures, with arbitrary endpoints and nonnegative integer powers. All factors use the \emph{same} medium realization. A unit-step kernel isolates the Boltzmann weight of its endpoint. Predetermined routes are fixed independently of the field and need not share either endpoint. Only the one-site marginals are assumed Gaussian, not the joint field.

Figure~\ref{fig:fork} illustrates the information lost when simultaneous observations are restricted to predetermined routes.

\begin{figure}[htbp]
\centering
\includegraphics[width=.95\linewidth]{figures/fork.pdf}
\caption{A four-step lattice diamond with three consecutive alternatives at $t=2$. The dotted line links the three open circles at that layer. The two displayed fixed routes visit the upper and middle sites but both miss the lower one. Any two routes miss at least one site in this layer; the missing site need not be the same for every pair of routes. Gray edges complete the set of admissible steps. The diagram illustrates reachability, not a sample of disorder.}\label{fig:fork}
\end{figure}

\begin{theorem}[A correlation-only strip]\label{th:main}
Fix an integer $k\ge1$, a strength bound $0<\varepsilon<1$, and positive $a_0,b_0$ with irrational ratio. Write $S_0=a_0\N_0+b_0\N_0$, where $\N_0=\{0,1,2,\ldots\}$. At every sufficiently large scale $L$ there is a diagonally stationary, ergodic medium $P$ such that:
\begin{enumerate}
\item Only disjoint blocks of $m=k+1$ consecutive sites on single time layers in a finite strip $|d|\le W$ have altered joint laws. Different blocks and the remaining sites are independent. Each block has a smooth density between $1-\varepsilon$ and $1+\varepsilon$ times the standard product density.
\item The simultaneous restriction of the field to any $k$ fixed directed routes has exactly its $Q$ law. All replica data at labels $LS_0\setminus\{0\}$ equal the $Q$ data.
\item $g_P>\mu$, and $f_P(\beta)>f_Q(\beta)$ at all sufficiently large $\beta$, in particular at every positive measured label. At each such $\beta$, the event of at most $\eta N$ visits to the strip has strictly negative limiting upper exponential Gibbs rate for some $\eta>0$. Its rate under $Q$ is zero. All maximizing paths eventually spend a positive fraction of their steps in the strip under $P$.
\end{enumerate}
One may take $W=O(\varepsilon^{-2}\log(2/\varepsilon))$ and $L\ge C/\varepsilon$ for $0<\varepsilon\le1/2$, with constants depending on $k,a_0,b_0$. These are sufficient scales, not sharp thresholds.
\end{theorem}

Our arguments separate three questions. Section~\ref{sec:data} identifies the field-law information carried by two labels. Sections~\ref{sec:witness}--\ref{sec:alias} turn competing forks into a speed gap and then make the measurement blind to it. Sections~\ref{sec:pin}--\ref{sec:micro} distinguish pinning to a band, sensitivity to changing a specified block, and occupation of a specified microscopic route.

\paragraph{Related work.}
Tanaka's random-coupling Ising examples \cite[pp.~19--21]{tanaka} give partition functions with equal integer moments and unequal expected logarithms. Taking a product of independent copies already makes this discrepancy extensive. Carron and Neyrinck \cite{carron} construct different multivariate lognormal fields with the same moment hierarchy. The issue here is not scalar moment indeterminacy. Meilijson \cite{meilijson} compares last-passage times over couplings with fixed site marginals. Here the change must be localized and preserve both multi-route laws and mixed replica moments. Basu, Sidoravicius and Sly \cite{basu} reinforce a diagonal or slow a bond; Alexander and Y{\i}ld{\i}r{\i}m \cite{ay} add a deterministic potential along a defect. Those perturbations change what a single route encounters. Our width may depend on strength, and our microscopic response theorem starts with an already pinned medium. The threshold for Gaussian translates used below is due to Ascensi \cite{ascensi}.

\section{What the measurements identify}\label{sec:data}
Let $\phi_v$ denote the density of $N(0,v)$, $\phi=\phi_1$, and $G$ a standard normal. For two labels $a,b$, define $S=a\N_0+b\N_0$. Products of unit-step kernels give exactly
$\E\exp(\sum_{\ell=1}^d r_\ell X_\ell)$ on $S^d$ at every finite list of distinct sites. Conversely expanding each finite kernel as a sum over paths shows that these transforms determine all mixed kernel moments. The expansion still works with fixed deterministic path coefficients. No independence of the coordinates is needed. Gaussian marginals imply that all such integrals exist by H\"older's inequality.

\begin{theorem}[Two-label field law]\label{th:boundary}
Fix an integer $k\ge1$ and put $m=k+1$. For $a/b$ irrational and standard-normal site marginals, the data determine the joint field law if $ab<2\pi$. If $ab>2\pi$, there are distinct smooth finite-block media with identical data, unchanged joint restrictions to every family of $k$ predetermined routes, and arbitrarily small local density perturbation. As Figure~\ref{fig:field-boundary} emphasizes, the assertion above $2\pi$ concerns the law, not unequal pressure at every such pair. We make no assertion at equality.
\end{theorem}
\begin{proof}
Distinct lattice pairs have distinct exponents. Summing floors over their triangle gives $\#(S\cap[0,R])=R^2/(2ab)+O(R+1)$. Tilting $\phi_v$ by $e^{sx}$ shifts it by $vs$ and multiplies it by $e^{vs^2/2}$. In the $e^{-\pi y^2}$ convention the translates therefore have shifts $\sqrt{v/(2\pi)}\,S$ and quadratic density $\pi/(vab)$ on the positive half-axis, zero on the negative half-axis. By Ascensi's Theorem~1.1 \cite{ascensi} these translates span $L^1(\R)$ if the positive density exceeds $1/2$ and do not if both densities are below $1/2$.

Suppose $ab<2\pi$. For two candidate laws with matching data, fix the tilts on coordinates other than $i$, initially on the grid. Weight each joint law by the exponential of this fixed linear combination and subtract their marginals on coordinate $i$. It has the form $\nu(dx)=q(x)\phi(x)\,dx$. Conditional Jensen and H\"older applied to the exponential weight show $q\in L^p(\phi)$ for every finite $p>1$, even for singular joint laws. If the other tilts are on the grid, $\nu$ annihilates $e^{sx}$ for $s\in S$. Convolution with $\phi_t$, $t>0$, multiplies each such transform by $e^{ts^2/2}$ and preserves the zeros. Its density is bounded in modulus by
\[
 \|q\|_{L^p(\phi)}\big(\E\phi_t(x-G)^{p'}\big)^{1/p'}
 \le C_{p,t}\exp\{-x^2/[2(t+p')]\},\qquad p'=p/(p-1).
\]
Choose $p$ large and $t$ small so $v=t+p'<2\pi/(ab)$. The density divided by $\phi_v$ is bounded and annihilates the complete translate system, so it vanishes. Gaussian convolution is injective by the Fourier transform. This extends coordinate $i$ to all real tilts. Repeat one coordinate at a time, allowing those already treated to have arbitrary real tilts. Equality of moment-generating functions gives equality of finite-dimensional laws.

If $ab>2\pi$, choose $r<1$ sufficiently close to one for $r^2ab>2\pi$. Incompleteness and real duality give a nonzero bounded real $h$ with $\|h\|_\infty\le1$ and $\E h(G+rs)=0$ for all $s\in S$. Define $u(x)=\E h(rx+\sqrt{1-r^2}G)$. Gaussian smoothing is injective on bounded functions (by Fourier transform of tempered distributions and local division by the nonzero Gaussian multiplier). Thus $u$ is nonzero, smooth and bounded by one, and $\E u(G+s)=0$ on $S$. On one $m$-site group per layer use the independent normal product density multiplied by $1+\varepsilon\prod_j u(x_j)$. Mean zero gives iid proper marginals. Tilting in each coordinate kills every grid correction. No $k$ prescribed paths meet an entire group. In contrast, $\E\prod_j u(X_j)$ changes by $\varepsilon(\E[u(G)^2])^m$. This proves distinction without a thermodynamic claim.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=.95\linewidth]{figures/field-boundary.pdf}
\caption{What two inverse temperatures identify, for $a,b>0$ with $a/b$ irrational and standard-normal marginals (Theorem~\ref{th:boundary}). The regions classify the \emph{field law}, not its pressure. Pressure separation is proved sufficiently far along each fixed irrational ray; the rest of region II is not decided by that result. The displayed axis window is illustrative; the curve is exact.}\label{fig:field-boundary}
\end{figure}

Three rationally linearly independent positive labels suffice at any scale. Their nonnegative semigroup has order $R^3$ distinct exponents below $R$. With other real tilts fixed, a difference of joint transforms is entire in one variable and has $\log^+$ maximum modulus $O(1+R^2)$ by Gaussian marginals and H\"older. A nonzero such function has $O(1+R^2)$ zeros in $|z|\le R$ by Jensen's formula on a larger disk centered at a point where it does not vanish. Iterate as above. A commensurate pair, by contrast, lies in a single lattice. If negative mixed exponents with both signs were available for an irrational pair, the resulting group would be dense, a different and much stronger experiment. Compactly supported Boltzmann weights would already be determined by the full local polynomial hierarchy. None of these uniqueness statements is a stable estimator from noisy observations.

\section{From a signed block to an extensive witness}\label{sec:witness}
Index a layer by $u=i-\lfloor t/2\rfloor$ and partition $\mathbb Z$ into consecutive $m$-tuples. The choice is invariant under translation by $(1,1)$. For the moment activate the entire plane. Let $h$ be a smooth odd function, bounded by one, positive on $(0,\infty)$. Give each group the density
\begin{equation}\label{eq:law}
 \prod_{j=1}^m\phi(x_j)\bigg[1-s(-1)^m\prod_{j=1}^m h(x_j)\bigg],\qquad 0\le s\le1/2.
\end{equation}
All proper marginals are iid. Its primitive $H(y)=\int_{-\infty}^y h(x)\phi(x)\,dx$ is strictly negative for every finite $y$. In a finite rectangle, a group seen only in part contributes no change of law. Freeze the exterior of a complete group. The optimum is $\max(B,\max_j(A_j+x_j))$, with $A_j$ the best score through $j$ omitting its weight and $B$ the best bypass (possibly $-\infty$). This exact decomposition uses that a path meets only one site on a layer. For $z\ge B$ the conditional distribution function is $\prod_j\Phi(z-A_j)-s\prod_j|H(z-A_j)|$, and it vanishes below $B$. Thus increasing any one strength improves the maximum stochastically. Differentiating the finite product law gives
\begin{equation}\label{eq:response}
 \partial_s\E_sT_N=\sum_G \E_s D_G,\qquad
 D_G=\int_B^\infty\prod_{j=1}^m |H(z-A_j)|\,dz .
\end{equation}
Here $G$ ranges over complete groups. $D_G$ depends only on its exterior. Normal tails bound the integrals. A monotone score function is not required.

\begin{lemma}\label{lem:gain}
For fixed $m,h$ as above, some $c>0$ satisfies $\partial_s\E_s T_N\ge cN$ for all sufficiently large even $N$, uniformly for $0\le s\le1/2$.
\end{lemma}
\begin{proof}
In iid disorder concatenate two-step diamonds, taking the better intermediate score in each and then the diagonal endpoint. These independent two-step scores have mean $1/\sqrt\pi$. For fixed $0<b<1/(2\sqrt\pi)$, $\Pp_Q(T_N\ge bN)\to1$; blockwise stochastic comparison gives the same lower bound for every $s$. Each deterministic path has score $N(0,N)$. The number of step strings with at most $\rho N$ turns is at most $2\exp\{NH_{\rm bin}(\rho)+o(N)\}$ for $0<\rho<1/2$, where $H_{\rm bin}(p)=-p\log p-(1-p)\log(1-p)$. Choose $H_{\rm bin}(\rho)<b^2/2$. The union bound shows with probability tending to one that every maximizer has at least $\rho N$ turns.

Cut the steps into chunks of fixed length $R>4(4m+5)/\rho$. Ignore a possible last partial chunk. Count those containing at least $4m+4$ internal turns. The others, boundary turns and the partial chunk account for at most $(4m+5)N/R+R$ turns. Hence a maximizing path has at least $\rho N/(2R)$ rich chunks for large $N$. In each rich chunk choose an internal cut with at least $2m$ turns on each side, hence at least $m$ steps of each type on each side. Each site of the cut's block can be reached from the chunk's initial point and followed to its end, since the change in horizontal index is at most $m-1$.

This reasoning picks a path using the disorder, so a separate estimate is needed for its rerouting costs. For a \emph{fixed} path enclose all alternative routes in the slab of horizontal indices within $R$ of its position at the corresponding layer, excluding the initial layer of the chunk. At most $R(2R+1)$ sites occur. The probability that any $|X|>M$ there is bounded by $p=R(2R+1)\Pp(|G|>M)$ and, for that path, disjoint chunks are independent. Over all choices of path and chunk subsets the chance that any path has at least $\rho N/(4R)$ bad chunks is at most $2^N2^{N/R}p^{\lceil\rho N/(4R)\rceil}$. A sufficiently large fixed $M$ makes this exponentially small.

Consequently at least $\rho N/(4R)$ rich good chunks occur with high probability, uniformly in $s$. In each, rerouting a maximizer through each $j$ loses at most $2RM$. Thus $T_N-2RM-M\le A_j\le T_N+M$ and $B\le T_N$. Integrate~\eqref{eq:response} over $[T_N+M+1,T_N+M+2]$. Every argument of $|H|$ belongs to $[1,2RM+2M+2]$, where its minimum is positive. This pointwise certification gives a uniform lower bound for the exterior quantity $D_G$; no conditional independence of the selected block was used. Distinct chunks have distinct cut layers. Sum this bound and use nonnegativity elsewhere.
\end{proof}

\begin{lemma}\label{lem:scale}
In iid disorder,
\[
 0\le \mu-\frac{\E_Q T_{2n}}{2n}\le \sqrt{2\log(n+1)/n}.
\]
\end{lemma}
\begin{proof}
A segment of length $n$ ending at $(i,n-i)$ can be followed by a segment with the reflected displacement $(n-i,i)$. Their expected passage times agree by iid reflection, and concatenation gives an expected sum at most $\E_QT_{2n}$. Divide a length $N$ diagonal path, with $N$ a multiple of $2n$, into $N/n$ segments. There are at most $(n+1)^{N/n}$ skeletons of segment endpoints. The maximum conditional on a prescribed skeleton (that is, the maximum over paths with that skeleton, not over conditioned disorder) has mean at most $N\E_QT_{2n}/(2n)$ and is $\sqrt N$-Lipschitz in the Euclidean norm of all site energies: its linear path functionals have that norm. Gaussian concentration bounds its centered exponential moment at $\lambda>0$ by $\exp(\lambda^2N/2)$. Summing over skeletons and optimizing $\lambda$ gives the upper bound after $N\to\infty$. Superadditive concatenation gives the lower bound.
\end{proof}

For all our media the two-layer diagonal shift is ergodic by independent layers. Concatenation supplies superadditivity for $T$ and $F$. The Gaussian path law and at most $2^N$ paths bound the expected positive part of $T_N$ linearly by the union bound, and a single deterministic path controls the negative part. Also
\begin{equation}\label{eq:entropy}
 0\le F_N(\beta)-T_N\le N\log(2)/\beta .
\end{equation}
The superadditive ergodic theorem gives the stated almost sure and mean limits. This argument applies as well to fixed-band models below.

\section{Aliasing the seam without losing its gain}\label{sec:alias}
First consider a single label. Use $h(x)=\tanh x$ in Lemma~\ref{lem:gain}. At strength $s=\min(\varepsilon,1/2)>0$ select a fixed box $N=2n$ for which $\E_Q T_N/N>\mu-cs/4$. After integrating the derivative, the perturbed finite-box expectation exceeds $\mu+3cs/4$ per step. Activate only full groups in the strip $|d|\le n+2m+2$; this covers the box and any group intersecting it. The finite-box law is unchanged. Concatenating its diagonal translates retains its positive speed gap.

Replace the score by $h_L(x)=\tanh[(L/(2\pi))\sin(2\pi x/L)]$. It is odd and $L$-periodic and converges pointwise to $\tanh x$. In this fixed box the density is bounded by a fixed multiple of the product density. Dominated convergence therefore preserves at least $cs/2$ of the gap for sufficiently large $L$. Meanwhile $\E[e^{rLX}h_L(X)]=e^{r^2L^2/2}\E h_L(G+rL)=0$ for all integers $r$ and standard-normal $X$. Correction terms to all joint grid moments factor into these zeros. By~\eqref{eq:entropy}, choosing $L$ large enough gives strict pressure separation even at the first measured label. One may not reapply Lemma~\ref{lem:gain} directly to $h_L$: its primitive need not have one sign.

The two-label construction must avoid using two periods for a nonconstant continuous function. Instead impose zeros \emph{after} Gaussian smoothing. For a fixed irrational pair $a_0,b_0$ form
\[
 P(z)=\prod_{r\in S_0\setminus\{0\}}\big(1-(z/r)^4\big),\quad
 F_L^{\rm an}(z)=z e^{-\alpha z^2}P(z/L),\qquad 0<\alpha<1/2 .
\]
Here $F_L^{\rm an}$ denotes an entire function, not a partition energy. This quartic product follows Ascensi's construction \cite[Section 2]{ascensi}. With $n(t)=\#\{0<r\le t:r\in S_0\}$ one has $n(t)\le C t^2$ for all $t$ and $\sum r^{-4}<\infty$. The product converges normally. Integration by parts yields
\[
 \sum_r\log(1+(R/r)^4)
 =\int_0^\infty \frac{4R^4 n(t)}{t(t^4+R^4)}\,dt
 \le C'R^2 .
\]
Telescoping the product gives $|P(z)-1|\le |z|^4(\sum r^{-4})e^{C'|z|^2}$. Choose $L_0$ so $\delta=C'/L_0^2<\min(\alpha,1/2-\alpha)$. Define $h_L(x)=K^{-1}\E F_L^{\rm an}(x+iY)$ for $Y$ standard normal. For all $L\ge L_0$ the integrand has absolute value at most
$(|x|+|Y|)\exp(-(\alpha-\delta)x^2+(\alpha+\delta)Y^2)$.
Hence one common $K$ makes all scores bounded by one. Conjugate symmetry and oddness make the scores real and odd; local complex domination gives smoothness. For $G,Y$ independent, $G+iY$ is rotationally invariant. Its angular average inside the entire function centered at $r$ equals the center value, with Fubini justified by the same bound. Thus
\begin{equation}\label{eq:alias}
 \E h_L(G+r)=K^{-1}F_L^{\rm an}(r),\qquad
 h_*(x)=\frac{x e^{-\alpha x^2/(1-2\alpha)}}{K(1-2\alpha)^{3/2}},
 \qquad \|h_L-h_*\|_\infty\le C L^{-4}.
\end{equation}
Indeed $h_*$ is obtained by setting $P=1$ and evaluating the Gaussian integral, enlarging the common $K$ if needed. For the error insert the telescoping bound, which contributes $L^{-4}$ and at most a polynomial of degree five against the same integrable Gaussian envelope. Unlike $h_L$, $h_*$ has strictly negative primitive at every finite argument.

Use $h_*$ in Lemma~\ref{lem:gain} and Lemma~\ref{lem:scale} to select $n=O(s^{-2}\log(2/s))$ for which the same finite witness beats $\mu+3cs/4$. Replace $h_*$ by $h_L$ in its strip. Center the one-group difference of expectations by subtracting the optimum with that group's scores set to zero. Its pointwise difference from the optimum is at most $\|x\|_\infty$. The difference of the two score products is at most $m\|h_L-h_*\|_\infty$. A telescoping replacement over $O(n^2)$ groups therefore costs at most $C_m n s L^{-4}$ per step, uniformly in the other groups' laws. Taking $L\ge C/s$ makes this cost smaller than $cs/4$ and $\log2/(L\min(a_0,b_0))<cs/4$. Superadditivity gives $g_P>\mu+cs/2$ after choosing constants with slack. Equation~\eqref{eq:entropy} gives the pressure claim in Theorem~\ref{th:main}.

Finally in~\eqref{eq:law} the correction to any monomial moment at exponents in $LS_0$ factors into $e^{r^2/2}\E h_L(G+r)$, zero by~\eqref{eq:alias} at each grid point. Partial groups are unchanged, and no $k$ fixed paths meet a full group. These arguments also prove equality on arbitrarily long fixed routes by their finite-dimensional laws. A direct nonpolynomial observation, $\prod_j h_L(X_j)$ on an active block, has expectation $-s(-1)^m(\E[h_L(G)^2])^m$ rather than zero. It is the specified instruments, not every possible observation, that miss the strip.

\section{Macroscopic pinning and response of a fixed probe}\label{sec:pin}
\paragraph{A gap forces strip contacts.}
Couple the medium to an iid copy $Y$ that agrees with $X$ off the strip. Inside use independent band fields of their respective types. For every path with at most $\eta N$ visits, $S_X\le S_Y+M\eta N+R_N(M)$ where
\[
 R_N(M)=\sum_{\substack{1\le t\le N\\ |d|\le W}}(|X_{t,d}-Y_{t,d}|-M)_+ .
\]
The sum includes all lattice sites of the proper parity. Its per-step limit is deterministic by two-layer ergodicity. Since $(|X-Y|-M)_+\le (|X|-M/2)_+ + (|Y|-M/2)_+$, this limit tends to zero uniformly over the strip laws at fixed width by their common Gaussian marginals. The low-contact event under $\mathsf G^X_{N,\beta}$ has probability at most $\exp\{\beta(M\eta N+R_N(M))\} Z_N^Y/Z_N^X$. Given a pressure gap $d_f>0$, choose $M$ so the tail limit is $<d_f/4$ and $\eta>0$ with $M\eta<d_f/4$. Its limiting upper exponential rate is at most $-\beta d_f/2$ almost surely. A speed gap gives the analogous exclusion of low-contact maximizers by the same pathwise comparison.

In iid disorder the event instead has exponential rate zero for \emph{every} fixed $\eta>0$. At fixed $\ell$, reach $(D,0)$ for $D>W+\ell$, concatenate disjoint-in-time $\ell$-squares diagonally, then return using a final connector with a bounded remainder. The connectors have $O(D+\ell)$ steps, meet the band at most that many times, and contribute $o(N)$ almost surely by Gaussian tails and Borel--Cantelli. The iid box log partition functions obey the strong law, so the restricted pressure has liminf at least $\E_Q F_{2\ell}/(2\ell)$. Take countably many $\ell\to\infty$ and use the unrestricted upper bound. This proves the contact part of Theorem~\ref{th:main}, not a claim of vanishing contact fraction in the iid sample. The same displaced boxes and the hard maximum give $g\ge\mu$ in any such strip. For the \emph{unperiodized} one-signed reference score, reversing the attractive sign gives $g\le\mu$ by blockwise comparison, hence $g=\mu$ at the reverse sign. No such sign test is asserted for the aliased scores.

\begin{theorem}[One adjustable microscopic probe]\label{th:probe}
Fix $k$ and an irrational ratio as in Theorem~\ref{th:main}. There is a fixed, displaced background strip and a disjoint central $m$-site group $G_t$ on each layer, all within a fixed master band. One can choose a single scale $L$, constants $\beta_0\ge1$, $s_*,c_*>0$, and media $P_s$, $0\le s\le s_*$, differing only in the strengths $s$ of the central groups. All route laws and mixed data specified in Theorem~\ref{th:main} still agree with iid. For all $0\le u<v\le s_*$ and all $\beta\ge\beta_0$, including every positive label in $LS_0$,
\[
 c_*(v-u)\le f_{P_v}(\beta)-f_{P_u}(\beta)\le J_m(v-u),
 \qquad J_m=\E\max_{j\le m}|G_j|,
\]
where $G_j$ are iid standard normals. The same bounds hold for $g_{P_v}-g_{P_u}$.
\end{theorem}
\begin{proof}
Fix a positive background strength, for instance $1/4$. The witness in Section~\ref{sec:alias} has a fixed width and box size and speed lower bound $\mu+4d$ for some $d>0$, uniformly for every sufficiently large $L$. Translate the background and its witness laterally by a fixed even displacement, leaving room for one central $m$-block at every layer. The connector argument transports the witness at zero asymptotic cost. Let $W'$ be a master half-width covering both, and $w$ a half-width covering the central blocks alone.

Vary the center according to~\eqref{eq:law} with the actual $h_L$. Centering at zero group weights gives absolute derivative at most $J_m$ for either $F_N$ or $T_N$ per group: as a function of these weights the absolute change is at most $\|x\|_\infty$, and the signed density multiplier has modulus at most one. At most $N$ such groups occur. Thus all per-step quantities and their limits are $J_m$-Lipschitz. Choose $s_*\le\min(1/2,d/J_m)$. All speeds are now at least $\mu+3d$. For $\beta\ge\beta_0\ge1$ with $\log2/\beta_0<d$ the pressure gap above iid is at least $2d$. The preceding master-band contact argument gives a common $\eta>0$ for which paths with fewer than $\eta N$ master visits have exponentially small Gibbs probability almost surely for \emph{each fixed} $s,L,\beta$ in range. The truncation estimate depends only on the uniform gap, Gaussian one-site tails and $W'$. Uniform convergence of the finite boxes in these parameters is not needed.

Choose an integer $H\ge W'+w+3$ and set $K_0=2H+3$. Use disjoint chunks of length $R\ge16K_0/\eta$, with only their terminal $R$ layers counted. In a sample in which the expected number of master visits is at least $\eta N/2$, let $p_C$ be the Gibbs probability of $K_0$ or more visits in chunk $C$. That expectation is at most $R+K_0 N/R+R\sum_C p_C$. For large $N$, at least $\eta N/(8R)$ chunks have $p_C\ge\eta/8$. Enclose every bridge joining two master-band points in a chunk within $|d|\le W'+R+w$. In a bad chunk some score there exceeds $M$ in modulus. By the union bound a fixed large $M$ makes the bad probability arbitrarily small, uniformly, and their indicators are independent across disjoint layers. With high probability at most $\eta N/(16R)$ chunks are bad. In fact the same proportion bound holds eventually almost surely by concentration for independent bounded indicators.

In each remaining rich-in-probability good chunk there are two master-band visits separated by at least $2H+2$ with joint probability at least $q_0=(\eta/8)/[R^2(2W'+1)^2]$, by the union bound over positions and times. At the middle layer $\lfloor(t_1+t_2)/2\rfloor$ between the two visit times, every site $j$ of the central group has correct lattice parity and transverse distance to either endpoint at most $W'+w$. It is therefore reachable on a bridge. Given \emph{these two endpoints}, the interior bridge is free. With at most $2^R$ competing bridges and score spread at most $2RM$, each site has unconditional Gibbs probability
\begin{equation}\label{eq:pj}
 p_j(X)\ge q_0\,2^{-R}e^{-2\beta RM}.
\end{equation}
At this layer decompose the energy as $F(x)=\beta^{-1}\log(e^{\beta B}+\sum_j e^{\beta(A_j+x_j)})$ with bypass omitted if impossible. Branch energies $A_j,B$ depend only on the exterior. At the realized block, $B\le F(X)$ and
\[
 -M\le F(X)-A_j=X_j-\beta^{-1}\log p_j(X)
 \le M+2RM+R\log 2+|\log q_0|.
\]
Thus the deficits are bounded in energy units uniformly at large $\beta$.

For clarity we derive the signed derivative for the \emph{reference} $h_*$. Given fixed exterior offsets let $\pi_j(x)=e^{\beta(A_j+x_j-F(x))}$. For distinct indices, repeated differentiation gives \[ \partial_{1}\cdots\partial_m F=(-1)^{m-1}(m-1)!\beta^{m-1}\prod_j\pi_j . \] Integrate by parts once in each variable using $H_*(x)=\int_{-\infty}^x h_*(y)\phi(y)\,dy<0$ in the signed derivative from~\eqref{eq:law}. Boundary terms vanish since $H_*$ has Gaussian tails and $F$ grows at most linearly, while higher derivatives are bounded for each fixed $\beta$. The resulting derivative is
\begin{equation}\label{eq:soft}
 D_\beta=(m-1)!\,\beta^{m-1}\int_{\R^m}
       \prod_{j=1}^m\big(|H_*(x_j)|\,\pi_j(x)\big)\,dx\ge0 .
\end{equation}
Partial groups produce zero. Equivalently, adding independent standard Gumbel variables divided by $\beta$ to all finite branch offsets represents $F$ as the expected maximum up to a constant, as one sees by multiplying their distribution functions. Averaging~\eqref{eq:response} over these shifts also proves positivity.

At a selected good group write $U=F(X)$. Integrate~\eqref{eq:soft} on $z\in[U+M+3,U+M+4]$, $x_1=z-A_1$ and $x_j=z-A_j-y_j/\beta$ for $2\le j\le m$, $0\le y_j\le1$. All arguments of the primitives lie in a common compact interval. The bypass is below $z$, and each $\pi_j\ge e^{-1}/(m+1)$. The volume is $\beta^{-(m-1)}$, canceling the prefactor. We obtain a constant $d_0>0$ independent of $\beta,L,s$. This is a bound on a quantity determined by the exterior, certified by pointwise inequalities at a realization, not a conditioning of the signed integral on the interior's being good.

Finally the actual signed derivative per central group differs from the reference derivative by at most $mJ_m\|h_L-h_*\|_\infty$, again centering at $F(0)$. Nothing compares the two full media here: both derivative integrals have the \emph{same} frozen exterior. For each $s$ the per-step sum of reference responses in the actual exterior has expected liminf at least $d_0\eta/(16R)$. Choose $L$ last so both labels exceed $\beta_0$ and the $O(L^{-4})$ error per step is less than half this constant. Every finite-volume derivative per step is bounded below by $-J_m$. Integrating over $[u,v]$, applying Fatou after adding $J_m$, and taking endpoint thermodynamic limits gives the lower bound. Letting $\beta\to\infty$ in~\eqref{eq:entropy} transfers it to speeds. No differentiation of a limiting pressure is involved.
\end{proof}

For a single unperiodized reference group per layer against iid bulk, if a strict speed gap is already known at a strength $s_0$, stochastic comparison preserves it at larger strengths in a fixed admissible interval. The same contact and bounded rerouting arguments at the maximum then bound the slope away from zero there. This conditional observation rules out a plateau inside the pinned phase; it supplies neither the initial gap nor the onset point.

\clearpage
\section{Contacts with one microscopic route}\label{sec:micro}
\begin{theorem}\label{th:micro}
In Theorem~\ref{th:probe}, prescribe deterministically one lattice site $z_t\in G_t$ on every layer. For each fixed $s$ in the stated interval and fixed finite $\beta\ge\beta_0$ there exist $\delta_\beta,c_\beta>0$ such that almost surely
\[
 \limsup_{N\to\infty,\ N\ {\rm even}}\frac1N
  \log\mathsf G_{N,\beta}^X\left\{\sum_{t=1}^N {\bf1}_{\{\gamma_t=z_t\}}\le\delta_\beta N\right\}
 \le -c_\beta .
\]
In iid the same event has exponential rate zero. In particular the sites may be a fixed central zigzag, along which all observed energies have exactly the iid law in both media. This conclusion already holds at $s=0$ because the background is pinned.
\end{theorem}
\begin{proof}
Use the common master-band contact fraction $\eta$, $K_0=2H+3$, $R\ge16K_0/\eta$ and the eventually small fraction of bad slabs from the preceding proof. For a path with at least $\eta N$ master contacts, count the complete chunks with at least $K_0$ contacts. Dropping the incomplete chunk costs at most $R$ visits and all thin chunks together cost at most $K_0N/R$. Each remaining chunk contains at most $R$ visits. After dropping at most $\eta N/(16R)$ bad slabs, at least $\kappa N$ good chunks remain for large $N$, with $\kappa=\eta/(4R)$.

In each chunk record the first and last master-band contact times and sites, if present. Reveal the path outside the \emph{open} intervals between them. A record imposes no constraint on interior contacts: an interior contact is automatically between the recorded first and last. In the fixed environment, conditional on this record, the unknown interiors are consequently independent Gibbs bridges between their recorded endpoints. Do not record the total number of contacts in a chunk, which would spoil this property. Call a good chunk eligible if its recorded endpoints have time separation at least $2H+2$. Eligibility depends only on the record and environment. Every good thick chunk counted above is eligible, hence records with fewer than $\kappa N$ eligible bridges are contained in the exponentially rare low-master-contact event.

Figure~\ref{fig:bridge} shows what remains free after the two endpoints have been recorded.

\begin{figure}[htbp]
\centering
\includegraphics[width=.95\linewidth]{figures/bridge.pdf}
\caption{One admissible bridge between two recorded master-band contacts for a schematic displaced background. Black dots mark its endpoints. A ring marks a possible midpoint hit on the prescribed central zigzag (teal dots). The dotted horizontal boundaries enclose the master band; the displaced strip is shaded more darkly. Neither the illustrated widths nor the particular bridge estimates a contact probability. Interior contacts are not fixed by the record.}\label{fig:bridge}
\end{figure}

For each eligible bridge use the same rounded-down middle layer. Its prescribed site $z_t$ is reachable by parity and distance. The bridge hits it with conditional probability at least $p_\beta=2^{-R}\exp(-2\beta RM)$ as in~\eqref{eq:pj}, now with its endpoints already given. These events are independent conditional on the record and each gives a different contact. The conditional lower-tail Chernoff bound gives probability at most $\exp(-\kappa p_\beta N/8)$ of at most $\kappa p_\beta N/2$ successes. Adding the exceptional-record bound gives the claim, with $\delta_\beta=\kappa p_\beta/2$ and any sufficiently small positive $c_\beta$. The iid restricted boxes avoid the whole master band and therefore the prescribed sites as well. No positive lower bound uniform in $\beta$ or microscopic geodesic contact theorem follows.
\end{proof}

\section{Controls and limits of the inference}
For the single-label score with period $12$, Gaussian quadrature for $\E h_{12}(G+12q)$ gives absolute values below $1.1\times 10^{-15}$ at $q=0,1,2,3$ and $0.911488$ at $q=1/4$. The simulations use $s=0.9$: the density in~\eqref{eq:law} is positive for $|s|<1$, although the proof uses $s\le1/2$. Finite-box comparisons at this strength, $k=1$, half-width $8$, using common random numbers give paired speed increments $0.03286\pm0.00154$, $0.01927\pm0.00101$ and $0.01402\pm0.00089$ for $n=24,96,192$ (one standard error, respectively $1536,512,256$ paired samples). For $k=2$ the corresponding increments are $0.00190\pm0.00081$, $0.00073\pm0.00056$, and $0.00163\pm0.00040$. These finite sizes do not establish either an asymptotic rate or a critical strength.

The paired observations are plotted separately for each block size in Figure~\ref{fig:paired-gains}.

\begin{figure}[htbp]
\centering
\includegraphics[width=.95\linewidth]{figures/paired-gains.pdf}
\caption{Mean paired increment in $T_{2n}/(2n)$ relative to iid in the single-label experiment. Both panels use period $12$, half-width $8$, strength $0.9$ and the same units, but \emph{different vertical scales}. Bars show one standard error from $1536$, $512$ and $256$ paired samples, respectively. The points are finite-box checks, not an extrapolation of pressure or passage speed.}\label{fig:paired-gains}
\end{figure}

For labels $1,\sqrt2$, $\alpha=0.12$, truncating the quartic product to the $61$ positive shifts up to $12$ and using 52 normal quadrature nodes per axis recovers four tested grid values at each of $L=6,9,15$ to absolute error below $4\times 10^{-17}$. At the off-grid shift $L/2$, the values before the common normalization are respectively $0.930936$, $0.362004$, $0.008024$. On $161$ points in $[-8,8]$ the maximum reference discrepancy times $L^4$ is $300.6$, $308.9$, $311.2$. Enumerating rich binary step strings gives $1152$ qualifying words at $(R,m)=(16,2)$ and $36$ at $(18,3)$; all pass the middle-cut test. A separate finite test verifies reachability for $3122$ endpoint/target triples.

The accompanying bridge control at $N=16$, $R=8$, half-width $W=2$ and $\beta=1.3$ enumerates all $12870$ nonuniformly weighted paths. Among $262$ first/last-and-exterior records, $42$ have two nonconstant hit indicators. Within each record the joint hit frequencies agree with the product of the two marginals to within $1.7\times 10^{-16}$. The same script compares the two derivative integrals for $m=2,3$ and $\beta=1,4,8$, with $h(x)=xe^{-x^2/2}$, $B=-0.1$ and the first $m$ entries of $A=(0.35,-0.25,0.1)$. With $201$ Simpson nodes per coordinate on $[-7,7]$, the largest absolute difference is $4.48\times 10^{-10}$. These are reproducible finite checks; independence in the theorem follows from which path data are revealed, not from numerical agreement.

The finite-strip width is chosen after the strength. The response on a fixed microscopic probe requires an already pinned background, and the positive microscopic-contact fraction may shrink as temperature decreases. Whether an arbitrarily weak, single microscopic correlation seam pins an otherwise iid polymer remains open here. Nor do we classify the product $ab=2\pi$, infer pressure separation for every $ab>2\pi$, extend blindness to adaptively selected routes, or identify a fluctuation exponent. The comparison changes the joint law of an environment. It is not a nonuniqueness result for a polymer whose full disorder law has been specified.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. Gemini Neon High provided a separate manuscript review. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begin{thebibliography}{9}
\bibitem{ay} K.~S. Alexander and G.~Y{\i}ld{\i}r{\i}m. Directed polymers in a random environment with a defect line. \emph{Electron. J. Probab.} 20 (2015), paper 6. \href{https://doi.org/10.1214/EJP.v20-3379}{doi:10.1214/EJP.v20-3379}.
\bibitem{ascensi} G.~Ascensi. On approximations by shifts of the Gaussian function. \href{https://arxiv.org/abs/0812.0476}{arXiv:0812.0476} (2008).
\bibitem{basu} R.~Basu, V.~Sidoravicius and A.~Sly. Last passage percolation with a defect line and the solution of the slow bond problem. \href{https://arxiv.org/abs/1408.3464}{arXiv:1408.3464} (2014).
\bibitem{carron} J.~Carron and M.~C. Neyrinck. On the inadequacy of N-point correlation functions to describe nonlinear cosmological fields: explicit examples and connection to simulations. \href{https://arxiv.org/abs/1201.1444}{arXiv:1201.1444} (2012).
\bibitem{meilijson} I.~Meilijson. Convex bounds for last passage percolation with dependent identically distributed weights. \href{https://arxiv.org/abs/2603.22541}{arXiv:2603.22541} (2026).
\bibitem{tanaka} T.~Tanaka. Moment problem in replica method. \emph{Interdisciplinary Information Sciences} 13 (2007), 17--23. \href{https://doi.org/10.4036/iis.2007.17}{doi:10.4036/iis.2007.17}.
\end{thebibliography}
\end{document}